\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.62\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Rooted SLE Loops and Quantum Spheres with Fixed Heavy Marks},
  pdfauthor={Da Wu},pdfsubject={Joint large deviations for rooted loops, conformal maps, and two cut fields},
  pdfkeywords={Liouville quantum gravity, quantum disk, large deviations, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\D}{\mathbb D}\newcommand{\T}{\mathbb T}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\Sph}{\widehat{\C}}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}\newcommand{\id}{\mathrm{id}}
\newcommand{\IL}{I^{\mathrm L}}\newcommand{\IC}{I^{\mathrm C}}
\newcommand{\s}{\sigma}\newcommand{\ze}{\zeta}
\newcommand{\kap}{\kappa}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}\newcommand{\cX}{\mathcal X}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}
\title[Rooted SLE Loops and Fixed Heavy Marks]{Rooted SLE Loops and Quantum Spheres\\with Fixed Heavy Marks}
\author{Da Wu}
\date{28 December 2026}
\keywords{Rooted SLE loop measure, Loewner energy, large deviations, Liouville quantum gravity, Gaussian multiplicative chaos}
\begin{document}
\begin{abstract}
We cut a Liouville sphere with fixed heavy insertions by an independent
rooted SLE loop conditioned to separate two points. We prove a joint large
deviation principle for the loop, the two uniformizing maps, the sides and
preimages of the marks, the two fields and their area measures. The cost
is the sum of the loop Loewner energy and the centered sphere action.
We express it in the disk charts by a common subtraction at the poles.
The state space retains contacts between a limiting loop and a marked point.
On the space requiring strict separation even the closed-set upper bound
can fail. For the loop estimate we stop at small capacity.
The two endpoint angles in the exterior disk have a joint law independent
of the SLE parameter. For the fields we prove a uniform Gaussian approximation
in the dual of the full Sobolev space on the disk.
\end{abstract}
\maketitle
\begin{center}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.9\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{Introduction and Main Results}
\contentsrow{entrance}{The Law at a Capacity Cutoff}
\contentsrow{compact}{Chords Outside a Shrinking Disk}
\contentsrow{rooted}{The Rooted Loop Principle}
\contentsrow{sphere}{Heavy Insertions Before Cutting}
\contentsrow{pullback}{Pullback to the Two Disks}
\contentsrow{conseq}{Consequences and Limits of the Comparison}
&\hyperref[refs]{References}&\pageref{refs}\\
\bottomrule
\end{tabular*}
\end{center}

\section{Introduction and Main Results}\label{intro}
Fix some points on the sphere. A loop through the origin separates the points
into two groups. How expensive is a prescribed partition? How does the cost
change if we also prescribe the Liouville fields on the two sides?

The first question already presents a difficulty. Circles through the root
can approach a marked point at zero Loewner energy. The probability of
exact contact is zero for any fixed positive SLE parameter, but deleting
contact configurations changes the large deviation problem. The second
question requires pulling a distribution back by two random maps, including
against functions that see their boundaries.

\subsection{The Rooted Loop}
Give $\Sph$ its round metric, with distance $d$. We use oriented Jordan
loops $\eta$ based at $0$, with the uniform distance modulo increasing
reparametrization of $[0,1]$. Denote this space by $\cL$ and the left
and right components by $\Omega_+,\Omega_-$. Thus $0$ is a point of the
loop. Fix a finite set $P\subset\Sph\setminus\{0\}$ with distinct
anchors $a,b\in P$. The labels $\s:P\to\{+,-\}$ are discrete,
with $\s(a)=+$ and $\s(b)=-$. Equip the following spaces with the
induced product metric.
\begin{align}
 \cX^\circ&=\{(\eta,\s): p\in\Omega_{\s(p)}(\eta)\text{ for all }p\in P\},\nonumber\\
 \cX&=\{(\eta,\s): p\in\overline{\Omega_{\s(p)}(\eta)}
                  \text{ for all }p\in P\}.\label{spaces}
\end{align}
A label at contact records the side from which the preimage approached the
boundary. We will prove the approximation property needed at every such
point of finite cost. No trace is permitted to self-intersect.

Let $\mathfrak n_\kap$ be Zhan's oriented rooted whole-sphere
$\mathrm{SLE}_\kap$ loop measure at zero \cite[Theorem~4.1]{zhan}.
Restrict to $a$ on the left and $b$ on the right, normalize to mass one
and record the labels. Denote this probability by $P_\kap$. Reversibility
gives the same unoriented law if one simply conditions on separation.
All statements concern sufficiently small $0<\kap<4$. Write $\IL$ for
loop Loewner energy in the convention of \cite{rw}, with chordal cost
$\frac12\int\dot W^2\,\dd t$ for half-plane capacity $2t$.
For speed $1/\kap$, a large deviation principle (LDP) with rate $I$ means
\[
 \liminf_{\kap\downarrow0}\kap\log P_\kap(O)\ge-\inf_O I,\qquad
 \limsup_{\kap\downarrow0}\kap\log P_\kap(F)\le-\inf_F I
\]
for every open $O$ and closed $F$, respectively. A good rate has compact
sublevels.

\begin{theorem}[Rooted Loops With Side Labels]\label{loop}
The laws $P_\kap$ on $\cX$ satisfy a good LDP at speed $1/\kap$ with
rate $\IL(\eta)$. With only the two anchors, on $\cX^\circ$ there is a
relatively closed set on which the upper bound with this rate fails.
This failure persists for the unoriented traces with spherical Hausdorff
distance.
\end{theorem}

\lead{Proof in outline.}
Lemma~\ref{angles} reduces the problem to a chordal SLE in the exterior
of a disk of radius $r$. Its endpoint distribution is independent of $\kap$.
Before the separation test, the loop differs from this chord by at
most $10r$ in uniform distance. We take
$\kap$ to zero at fixed $r$, using Abuzaid and Peltola
\cite[Corollary~1.3]{ap}. Lemma~\ref{small} identifies the limiting
cost as $r$ decreases. Lemma~\ref{move} realizes all side choices at
contacts. Section~\ref{rooted} gives the two bounds and the counterexample.

\lead{A test for exponential cost.}
After inversion about the root, a partition costs zero exactly when a
straight line weakly separates the two labelled sets. Four vertices
of a square with alternating signs have strictly positive cost
(Corollary~\ref{partition}). This test includes the effect of conditioning
on the anchors.

\subsection{The Marked Sphere}
Let $\dd A_g=g(z)\dd^2z$ with $g(z)=4/(1+|z|^2)^2$. Take distinct fixed
points $p_j$ and orders $0<\chi_j<2$ with
\[
 \delta=\sum_j\chi_j-4>0,\qquad
 \Lambda>0,\qquad \kap=\gamma^2,\quad Q=2/\gamma+\gamma/2 .
\]
Include all nonroot marks in $P$. The anchors may themselves be marks.
One mark may be the root. Let $X$ be the round-mean-zero Gaussian free
field (GFF) with covariance
\begin{equation}\label{kernel}
 G(z,w)=\log\frac1{|z-w|}-\tfrac14(\log g(z)+\log g(w))+c_0,\qquad
 c_0=\log 2-\tfrac12,\qquad S=\sum_j\chi_jG(\cdot,p_j).
\end{equation}
Use continuous extension off the diagonal at infinity.
Write $\mathopen{:}e^{\gamma X}\mathclose{:}$ for Wick normalization against round area.
Set $M_\gamma=e^{\kap c_0/2}e^S\mathopen{:}e^{\gamma X}\mathclose{:}\dd A_g$, and let
$R_\gamma=M_\gamma(\Sph)$. Take the probability proportional to
\begin{equation}\label{weight}
 \exp\{((\delta-\kap)t-\Lambda e^tR_\gamma)/\kap\}
                         \,\dd t\,\PP_X(\dd X).
\end{equation}
This is the heavy sphere in \cite[(2.18)]{lrv} with
$\alpha_j=\chi_j/\gamma$, $\mu=\Lambda/\kap$, in round coordinates.
Write $Y_\gamma=S+\gamma X+t$, $\mu_\gamma=e^t M_\gamma$.
Take the loop independently with law $P_\kap$.

Use conformal maps $F_\pm:\overline\D\to\overline{\Omega_\pm}$ fixed by
three boundary values chosen continuously from the oriented loop,
the first being $F_\pm(1)=0$ (Section~\ref{pullback}). Put
$|F'|_g=\sqrt{g(F)}|F'|$, the derivative from Euclidean to round length,
interpreted in local coordinates. The cut variables are
\begin{equation}\label{observables}
 U_{\gamma,i}=Y_\gamma\circ F_i+(2+\kap/2)\log|F_i'|_g,\qquad
 m_{\gamma,i}=(F_i^{-1})_*(\mu_\gamma|_{\Omega_i}),\qquad i=+,- .
\end{equation}
We keep the loop with its labels, both maps, and, for $p\in P$,
\[
 w_p=F_{\s(p)}^{-1}(p),\qquad
 r_p=(1-|w_p|^2)|F'_{\s(p)}(w_p)|_g
\]
with $r_p=0$ at contact. At the root the two preimages are always $1$.
The maps have the uniform spherical metric, $w_p\in\overline\D$, and
$r_p\in[0,\infty)$. The fields have the norm of
$E=(H^1(\D))^*$ and the finite measures have weak convergence on
$\overline\D$. We also allow the ambient field and area, in $H^{-1}(\Sph)$
and the weak topology, respectively.

Let $V$ be the round-mean-zero subspace of $H^1(\Sph)$ and define
\begin{align}
 D(v)&=\frac1{4\pi}\int_{\Sph}|\nabla_gv|^2\dd A_g,\qquad
 R(v)=\int_{\Sph}e^{S+v}\dd A_g,\nonumber\\
 \cA(v,t)&=D(v)-\delta t+\Lambda e^tR(v),\qquad
 m_*=\min_{V\times\R}\cA .\label{action}
\end{align}
\begin{theorem}[Cutting With Fixed Sphere Marks]\label{joint}
The loop and its labels, the maps $F_i$, the marked data $(w_p,r_p)$,
the two pairs in \eqref{observables} and the ambient pair
$(Y_\gamma,\mu_\gamma)$ jointly satisfy a good LDP at speed $\gamma^{-2}$.
For $(\eta,\s)\in\cX$, $v\in V$ and $t\in\R$, set $Y=S+v+t$.
The cost is
\begin{equation}\label{cost}
             \IL(\eta)+\cA(v,t)-m_*
\end{equation}
at the geometric data of $(\eta,\s)$ with ambient pair
$(Y,e^Y\dd A_g)$ and disk pairs
\[
 \big(Y\circ F_i+2\log|F_i'|_g,\ 
              e^{Y\circ F_i}|F_i'|_g^2\dd^2z\big),\qquad i=+,-.
\]
Disk area assigns zero mass to the boundary. The cost is infinite
off this graph. For any projection take the infimum over the omitted
coordinates.
\end{theorem}

\lead{Proof in outline.}
The sphere calculation in Section~\ref{sphere} keeps the area together
with the field. Independence gives the sum in \eqref{cost}. Pullback of
a general negative Sobolev distribution across a seam is discontinuous.
Lemma~\ref{gausspull} instead proves exponential approximation for this
specific Gaussian law by bounding a covariance kernel on the disk.
The negative-moment estimate in Lemma~\ref{inverse} transfers that
approximation through \eqref{weight}. The area restriction is continuous
at every finite-cost configuration.

\lead{What is determined.}
One may prescribe the preimages of the marks in the two disks
and the two area measures simultaneously. The fields share one ambient
regular part. The theorem imposes no separate charge threshold on either
side. It does not include random quantum boundary lengths. In particular,
the disk area measures do not provide a continuous operation for extracting
those lengths. Proposition~\ref{seam} gives the equivalent rate in disk
coordinates. Even when the seam hits a pole, clipping in the sphere
coordinates gives a single convergent sum of the two cut energies.

\subsection{Relation to Previous Results}
Zhan \cite{zhan} constructs both rooted and unrooted measures.
The stopped density used below is already in his proof. The chordal
LDP in the Hausdorff topology is due to Peltola and Wang \cite{pw}.
We use the full uniform version of Abuzaid and Peltola \cite{ap} in
order to retain the order of traversal and the disk coordinates.
The shrinking-domain argument uses the energy theory of Rohde and
Wang \cite{rw} and Wang \cite{w}. It keeps the two ends of the
approximating chord distinct until after the chordal LDP.

The normalization matters. The interface from the circle chaos welding
of Hughes \cite[Theorem~1.4]{hughes} has cost $\IL+2\vartheta$, with
$\vartheta$ electrical thickness relative to two fixed points. The
whole-sphere loop restriction of Fan and Tu \cite[Theorem~3]{ft}
uses an annulus and an unrooted measure. Neither result is used to
change the law of our loop. A marked point on the trace drawn from
a random length, followed by a change of coordinates, would require
its own disintegration.

Lacoin, Rhodes and Vargas \cite{lrv} give the heavy sphere field LDP.
We include the area and give the estimates needed to pass to the
moving disks, using Gaussian hypercontractivity as in the disk analysis
of Fan and Tu \cite[\S3]{unit}. This order of sampling differs from
putting insertions on disks after using the welding identity of Ang,
Holden and Sun \cite{ahs}. Here the independent objects are a normalized
marked sphere and a normalized rooted loop. No disk partition function
is part of their product law.

\section{The Law at a Capacity Cutoff}\label{entrance}
In this section $\mathfrak n_\kap$ has no separation condition. Write $d_\kap=1+\kap/8$.
For a bounded nontrivial continuum $K$ let $c(K)$ be its ordinary
logarithmic capacity, in length units. Thus the exterior map fixing
infinity has leading term $c(K)z$, and Zhan's time is $\log c(K)$.
We fill bounded complementary components for this definition. Write
$H_r=\{c(\eta)>r\}$. The measure gives zero mass to loops through any
additional fixed point. Indeed Zhan's rooted law at infinity is
translation invariant and almost every trace has zero area by its
locally finite $d_\kap$-dimensional content
\cite[Theorem~4.1(iv),(v)]{zhan}. Tonelli gives the assertion at every
finite point, and inversion gives it for the root at zero. In particular
$c(\eta)$ is defined almost everywhere.

\begin{lemma}[Endpoint Law]\label{angles}
There is a finite positive $C_\kap$ such that
$\mathfrak n_\kap(H_r)=C_\kap r^{d_\kap-2}$. Under the normalized restriction
to $H_r$, stop at the first arc $K$ with $c(K)=r$. Write
$\Psi:\D^*\to\Sph\setminus K$, $\D^*=\{|z|>1\}\cup\{\infty\}$,
with $\Psi(z)=rz+O(1)$ at infinity. The preimages of the tip and
the root are $u=e^{i\lambda}$ and $v=e^{iq}$. The joint distribution is
\begin{equation}\label{gap}
       \frac{\dd\lambda}{2\pi}\,\frac{\sin(x/2)}4\dd x,\qquad
       x=(\lambda-q)\bmod 2\pi\in(0,2\pi).
\end{equation}
Conditionally on the initial arc, the remainder in exterior coordinates
is chordal $\mathrm{SLE}_\kap$ from $u$ to $v$.
\end{lemma}

\begin{proof}
For $\kap<4$ we have simple loops and no disconnection before the
return to the root. At a fixed capacity cutoff use Zhan
\cite[(4.10), (4.19), (4.28) and proof of Theorem~4.1(vi)]{zhan}.
With respect to the initial whole-plane $\mathrm{SLE}_\kap(2)$ from
zero to infinity, the stopped measure has density
\begin{equation}\label{Q}
 b_\kap\,r^{d_\kap-2}|u-v|^{1-8/\kap}
\end{equation}
for a constant $0<b_\kap<\infty$ independent of $r,u,v$. This is a
density for stopped paths, before imposing the two side events.
The future probability kernel is the chordal one by (4.3) there.

For clarity, in the whole-plane law the angular difference satisfies
$\dd x=\sqrt\kap\,\dd B+2\cot(x/2)\dd t$ by \cite[(3.4)--(3.6)]{zhan}.
Its law is stationary by scale invariance. The invariant density is
proportional to $\sin(x/2)^{8/\kap}$ on $(0,2\pi)$.
Indeed the zero-flux equation is
$(\kap/2)p'=2\cot(x/2)p$. In the general stationary equation
a nonzero constant flux would give opposite signs near the two ends,
as the primitive of $\sin(x/2)^{-8/\kap}$ diverges in both directions.
Rotation invariance makes $\lambda$ conditionally uniform given $x$.
Multiplication by \eqref{Q} cancels the large power since
$|u-v|=2\sin(x/2)$. Integration gives the mass formula and \eqref{gap}.
In particular, putting $L_q=\int_0^{2\pi}\sin(x/2)^q\dd x$,
\[
 C_\kap=b_\kap 2^{1-8/\kap}\frac{4}{L_{8/\kap}},
 \qquad L_q=\frac{2\sqrt\pi\,\Gamma((q+1)/2)}{\Gamma(1+q/2)} .
\]
Here $b_\kap=2^{\kap/8+8/\kap-2}/\widehat c$ with the Green function
constant of \cite[(4.10)]{zhan}. This agrees with the finiteness
calculation in the proof of Theorem~4.1(vi) there. The integral is over
a full turn because the gap in \eqref{gap} is oriented.
\end{proof}

Use uniform distance modulo increasing reparametrization also for paths
with different endpoints. Denote this distance by $d_F$. If $\xi$ is
the exterior chord, let $\beta_r=r\xi$, a chord in
$D_r=\Sph\setminus\overline{B(0,r)}$.
\begin{lemma}[Uniform Comparison]\label{uniform}
For every initial slit and remainder as above,
\[
                        d_F(\eta,\beta_r)\le 10r .
\]
The bound also holds for deterministic Jordan loops cut at capacity $r$.
\end{lemma}
\begin{proof}
For an arc containing $0$ with capacity $r$, $|z|\le4r$ on the arc.
Indeed $1/\Psi(1/w)$ is univalent in the disk, has derivative $1/r$
at zero and omits $1/z$ for each nonzero point of the arc. Apply
Koebe's quarter theorem. The exterior map extends continuously to
the circle with values in the arc. The function $\Psi(z)-rz$ is
holomorphic at infinity, so the maximum principle gives the bound
$5r$ on the whole exterior disk in the plane, with infinity matched
to infinity. Match the initial arc to the starting point of the
chord and the remainder by $\Psi$. The constant interval in this matching
is the uniform limit of strictly increasing time changes. Round distance
is at most twice Euclidean distance.
\end{proof}

\begin{lemma}[A Chord With Random Endpoints]\label{mixed}
For each fixed $r>0$ the joint endpoint and chord model of
Lemma~\ref{angles} has the following representation. Sample
$(\lambda,x)$ by \eqref{gap} and an independent standard chord from
$i$ to $-i$ in $\D^*$. Apply a M\"obius map and multiply by $r$.
This construction has a continuous extension to $x=0,2\pi$ with
constant paths. On the input product the good rate is just the
standard chordal energy. The energy of a nonconstant output is the
chordal energy in $D_r$.
\end{lemma}
\begin{proof}
Use the map
\[
     z\longmapsto e^{i(\lambda-x/2)}\frac{z+t}{1+tz},
 \qquad t=\frac{\cos(x/2)}{1+\sin(x/2)}.
\]
It takes $i,-i$ to $u,v$. When $t\to\pm1$ it converges to a constant
locally uniformly off $\mp1$. Every admissible limiting standard chord
is compact and meets the circle only at its two endpoints. Hence the
asserted continuity holds also for moving chords converging to such a
chord. Inversion identifies the standard chordal problem with one in
a disk. Apply \cite[Corollary~1.3]{ap} and conformal invariance.
The angle law has full support on the compact cylinder, including the
end circles. For the upper bound one may project a closed subset
of the product onto the chord factor, since the other factor is compact.
For the lower bound use an open rectangle. We work in the subspace
of chords avoiding the rest of the boundary. It carries the full SLE
law for $\kap<4$ and contains every finite-energy chord by
\cite[Proposition~2.1]{wc}. Taking the closure of a relatively closed
set in the ambient simple-curve space therefore adds no finite-cost
point, so restriction to this subspace preserves the LDP.
\end{proof}

\section{Chords Outside a Shrinking Disk}\label{compact}
We give the deterministic compactness argument separately. A chord
below includes its endpoints and otherwise lies inside its domain.
For a simple loop $\eta$ starting at zero use
\begin{equation}\label{loopdef}
 \IL(\eta)=\lim_{s\downarrow0}
  \IC_{\Sph\setminus\eta[0,s]}(\eta[s,1]).
\end{equation}
The endpoints in this formula are the prime ends of the tips.
The costs increase as $s$ decreases by chordal additivity.
See \cite[\S2]{rw} for root invariance and conventions.

\Needspace{10\baselineskip}
\begin{lemma}[The Shrinking Disk]\label{small}
Let $r_n\downarrow0$. Let $\beta_n$ be oriented chords in $D_{r_n}$
with spherical diameters bounded away from zero and
$\sup_n\IC_{D_{r_n}}(\beta_n)<\infty$. A subsequence converges in
$d_F$ to a based Jordan loop $\eta$ and, choosing a subsequence
realizing the lower limit,
\[
            \IL(\eta)\le\liminf_n\IC_{D_{r_n}}(\beta_n).
\]
Conversely every based Jordan loop of finite energy admits chords
in $D_r$ converging to it with costs at most $\IL(\eta)$ for all
sufficiently small $r$.
\end{lemma}

\begin{proof}
\lead{Reflection and compactness.}
A full chord of energy bounded by $M$ in a round disk is the image
of its hyperbolic geodesic by a $K(M)$-quasiconformal self-map fixing
the endpoints. This is the uniform quasichord estimate
\cite[Proposition~2.1]{wc}, also used in
\cite[\S2 and Lemma~2.12]{rw}. Reflect the self-map across the
boundary circle. The union of the chord and its reflected copy is
therefore a $K(M)$-quasicircle, since the doubled geodesic is a
generalized circle. The reflected chord lies in $\overline{B(0,r_n)}$.

Take three cyclically ordered image points at pairwise spherical
distances bounded below. They exist by the diameter assumption and
the intermediate value theorem, and one may take the starting endpoint
as the first. Precompose the sphere maps by circle-preserving
M\"obius maps to fix these three source points, choosing the order so
that the original chord is traversed first. Compactness of normalized
quasiconformal maps gives a subsequence converging uniformly, with
inverses, to a sphere homeomorphism. As the reflected chords shrink
to a point, their source arcs have diameters tending to zero by uniform
equicontinuity of the inverses. The complementary arcs thus parametrize
a full limiting circle, starting and ending at the preimage of zero.
Linearly rescaling their angular intervals gives uniform convergence
$\beta_n\to\eta$ on $[0,1]$ to a simple based loop.

\lead{Retention of the cost.}
Fix $0<s<1$. Delete the initial part of the chord and put
\[
 B_n=\overline{B(0,r_n)}\cup\beta_n[0,s],\qquad B=\eta[0,s],
 \qquad O_n=\Sph\setminus B_n,\quad O=\Sph\setminus B.
\]
The continua converge in Hausdorff distance and are uniformly locally
connected. To see the latter, two sequences of arc points at distance
tending to zero have parameters whose difference tends to zero, by
injectivity of $\eta|_{[0,s]}$ and uniform convergence. The joining
subarcs have vanishing diameter. For one disk point and one arc point
the latter's parameter tends to zero, so join it to the initial endpoint
and use the disk. Two disk points are immediate. Finitely many initial
indices cause no problem.

Normalize Riemann maps $h_n:\D\to O_n$ and $h:\D\to O$ at a common
interior point off the entire limiting loop with fixed derivative
argument in a local chart. Then $h_n\to h$ uniformly on the closed
disk in the spherical metric. Here we use kernel convergence and the
uniform boundary extension theorem for uniformly locally connected
complements, as in \cite[Lemma~2.12]{rw}. We give details of the
boundary estimate below. The inverse images on the circle of the
current tip and the terminal point converge to the corresponding
prime ends of $O$. Indeed every cluster point maps to the indicated
endpoint of the arc $B$, and an endpoint of a simple slit has only
one prime end there, by the planar arc theorem. The two limits are
distinct.

The pulled-back remaining chords have bounded energy by additivity.
Identify their endpoints with a fixed pair by disk automorphisms
converging to the identity after a fixed normalization. By compactness
and lower semicontinuity of the chordal rate
\cite[Corollary~1.3]{ap}, a further subsequence has a limiting chord
with energy at most the lower limit of the remaining costs.
Uniform convergence of the forward maps identifies its image with
$\eta[s,1]$. This step uses only forward maps at the boundary.
Consequently
\[
 \IC_O(\eta[s,1])\le\liminf_n\IC_{D_{r_n}}(\beta_n).
\]
Take $s\downarrow0$ in \eqref{loopdef}.

\lead{Boundary estimate.}
The spherical areas of the images of the maps $h_n$ are at most $4\pi$.
For $\ze\in\T$, integrate the squared spherical lengths of the
images of $\D\cap\partial B(\ze,u)$ against $\dd u/u$ between
$\epsilon$ and $\sqrt\epsilon$. By Cauchy--Schwarz the result is
at most $2\pi$ times that area. Some such crosscut therefore has
image length $O(|\log\epsilon|^{-1/2})$, uniformly in $n,\ze$.
The individual maps extend by local connectivity. The endpoints
can be joined in $B_n$ by an arc of uniformly small diameter using
the preceding construction (or a point if they agree). Together
they form a small Jordan curve. The two sides in the source map
locally to opposite sides, so the image of the cap is on the side
away from the common interior base point. It is the small side since
the base point stays a positive distance from $B_n$ and the entire
Jordan curve lies in a small spherical ball about a point of $B_n$.
This gives boundary equicontinuity. Interior convergence follows
from the kernel theorem, since the complements converge and $O$
is connected. This proves the claimed uniform convergence.

\lead{Recovery.}
Stop the given loop at its first initial arc of capacity $r$.
Capacity varies continuously and increases strictly on a simple
initial arc, by kernel convergence and strict monotonicity of conformal
radius viewed from infinity. We only need a short bounded initial
arc. The remaining chord in exterior coordinates scaled by $r$ has
cost at most \eqref{loopdef}. Lemma~\ref{uniform} gives convergence.
\end{proof}

\section{The Rooted Loop Principle}\label{rooted}

\subsection{Approaching Prescribed Contacts}
The label constraint in $\cX$ is closed relative to $\cL$.
Indeed, after a uniform perturbation of an oriented Jordan loop,
every fixed point away from it stays on its side. This follows by
winding number in a chart with a fixed point of the other component
sent to infinity, or by the homotopy of the loop in the twice-punctured
sphere. In particular all loops in $\cX$ have spherical diameter
bounded away from zero, since a sufficiently small ball about the root
misses both anchors and its exterior is connected.

\begin{lemma}[Recovery at Contacts]\label{move}
For each $(\eta,\s)\in\cX$ with $\IL(\eta)<\infty$, there exist
$(\eta_n,\s)\in\cX^\circ$ converging to it with
$\IL(\eta_n)\to\IL(\eta)$.
\end{lemma}
\begin{proof}
Choose a plane chart with the loop and all marked points finite.
For each point $p$ on the loop other than the root in the list, take
$z_{p,n}\in\Omega_{\s(p)}$ converging to $p$. Keep the root and the
remaining listed points fixed. There are polynomials $P_n$ taking
values $p-z_{p,n}$ at $z_{p,n}$ and zero at the fixed points.
Lagrange interpolation of bounded degree gives convergence to zero
with all derivatives on compact sets since the limiting nodes are
distinct. Multiply by a smooth cutoff equal to one on a disk strictly
containing all these points and the loop. Adding the result to the
identity gives orientation-preserving diffeomorphisms $\Phi_n$ for
large $n$ because their displacements have Lipschitz constant less than one
and compact support. They are holomorphic on a fixed neighborhood
of the loop and its bounded component. Thus $\eta_n=\Phi_n(\eta)$
has the required sides.

Here energy convergence needs more than uniform convergence of traces.
Use Wang's identity \cite[Theorem~8.1]{w}. With $f$ the interior
map from $\D$, $g_1$ the exterior map from $\D^*$ fixing infinity
with positive leading coefficient, and $N(h)=h''/h'$, it reads
\begin{equation}\label{dir}
 \IL(\eta)=\pi^{-1}\int_\D|N(f)|^2+\pi^{-1}\int_{\D^*}|N(g_1)|^2
                 +4\log\frac{|f'(0)|}{g_1'(\infty)}
\end{equation}
with planar area in both integrals. The interior map is $\Phi_n f$
(where juxtaposition denotes composition here). The chain rule and
$\int_\D |f'|^2<\infty$ give convergence of the first term.

Let $g_n^*$ be the exterior maps of $\eta_n$ with the same normalization
as $g_1$. They converge uniformly up to the boundary by the Rad\'o
theorem for uniformly convergent parametrizations of Jordan curves,
after inversion at a fixed interior point. Leading coefficients
converge by local conformal convergence. For a fixed $h>0$ small,
\[
 T_n=(g_n^*)^{-1}\circ\Phi_n\circ g_1,\qquad 1<|z|<1+h,
\]
is univalent and takes the unit circle homeomorphically to itself.
It converges uniformly to the identity on a closed smaller collar.
Indeed, the images stay in a bounded set and any cluster point of
their exterior preimages is identified by uniform forward convergence
and injectivity of $g_1$ on the closed exterior. Reflection across
the circle gives convergence with the first two derivatives on a
still smaller collar, including the boundary. In the collar,
\[
 N(g_n^*)\circ T_n\,T_n'
   = N(g_1)+(N(\Phi_n)\circ g_1)g_1'-N(T_n).
\]
The right side converges in $L^2$ to $N(g_1)$, since the image of the
collar under $g_1$ has finite area. For $1<|z|<1+h'$ inside this
smaller collar, change variables by $T_n$. This proves convergence
of the integrals on the image collars. Their outer curves converge
smoothly to $|z|=1+h'$, and the remaining regions stay a positive
distance from the unit circle. There the integrands converge locally
uniformly, with $N(g_n^*)=O(|z|^{-3})$ uniformly near infinity by
the Laurent expansions. This proves convergence of both integrals
and finiteness for the perturbed curves by the characterization
in \cite[\S8]{w}. The last term of \eqref{dir} converges as well.
\end{proof}

\subsection{Bounds Before and After Normalization}
\begin{proof}[Proof of the LDP in Theorem~\ref{loop}]
For a Borel subset $B\subset\cX$ let $N_\kap(B)$ be the mass under
$\mathfrak n_\kap$ of strictly labelled, correctly separated loops in $B$.
For every sufficiently small fixed $r$ all these loops belong to $H_r$
up to a null set, since the Koebe diameter bound for the filled
loop precludes separation at smaller capacity. Thus
\begin{equation}\label{normal}
 \frac{N_\kap(B)}{C_\kap}
       =r^{d_\kap-2}\PP_r\{(\eta,\s)\in B\cap\cX^\circ\},
\end{equation}
where the event on the right includes the correct sides of the anchors
and $\PP_r$ is the normalized capacity restriction.
At fixed $r$, $\kap\log r^{d_\kap-2}\to0$.

For closed $B$, consider each of the finitely many possible labels
$\s$ separately. In the chord model require
\[
      \inf_{\eta':\,(\eta',\s)\in B}d_F(\beta_r,\eta')\le 10r .
\]
This is a closed condition on the input of Lemma~\ref{mixed} even if
the infimum is unattained. Lemma~\ref{uniform} shows that it is necessary.
For small $r$ constant chords cannot qualify, by the diameter bound.
The upper bound is therefore minus the infimum of the corresponding
chord costs, after taking the least over the labels. The lower limit
of these infima as $r\downarrow0$ is at least $\inf_B\IL$. Indeed, given
a sequence with bounded costs, take a subsequence with fixed label,
choose witnessing loops at distance at most $11r$, and apply
Lemma~\ref{small}. The witnesses converge to the same simple loop,
which satisfies the closed side constraints and belongs to $B$.
This gives the upper bound in \eqref{normal}.

For open $B$ take first a strictly labelled finite-cost point.
Some $d_F$-ball about its loop has the same strict labels and lies
in the indicated section of $B$. Choose $r$ with $30r$ less than that
radius and use the deterministic recovery chord of Lemma~\ref{small}.
Its endpoints are distinct. By Lemma~\ref{mixed} an open neighborhood
of its input gives chords within $10r$ of that chord. Every realization of the stopped experiment over this neighborhood
then gives a loop in the ball by Lemma~\ref{uniform}.
The lower bound in \eqref{normal} is at least minus the cost of the
chosen loop. Apply Lemma~\ref{move} to pass to points of $\cX$ with contacts.

For $B=\cX$ a generalized circle through zero can strictly separate
the anchors and miss the remaining list. To obtain one, invert the root to
infinity and choose a separating line in generic position. Generalized circles
have zero energy. Hence $0<N_\kap(\cX)<\infty$ for small $\kap$ and
$\kap\log(N_\kap(\cX)/C_\kap)\to0$. Taking the ratio gives the
probability bounds, without assuming any estimate on $C_\kap$ itself.

Finally for a sequence with bounded loop costs in $\cX$ choose recovery
chords for its members with $r_n\downarrow0$ and $d_F$ errors tending
to zero. Lemma~\ref{small} yields subsequential convergence and the
lower-limit inequality. Closedness of the side constraints and finiteness
of the label set give compact sublevels.
\end{proof}

\subsection{Failure on the Strict State Space}
\begin{proof}[Proof of the remaining assertion of Theorem~\ref{loop}]
Use just the anchors and write $K$ for the unoriented traces of
$\{\IL\le1\}$ in $\cX$. This is compact in spherical Hausdorff distance
$d_H$ by the preceding proof. For each fixed $\kap$ a sampled loop
has infinite energy almost surely. Indeed on $H_r$ its remaining
chord has Brownian driving function, of infinite Dirichlet energy
by quadratic variation. Finite loop energy would bound this cost.
This null event stays null under the separation restriction, and
energy is invariant under reversal.

Moving a separating line in the inverted plane until it almost contains
the image of $a$ gives strict zero-cost circles arbitrarily close to $a$.
The lower bound already proved thus gives
$\lim_{\kap\downarrow0}\kap\log P_\kap\{d(a,\eta)<1/n\}=0$
for each $n$. Choose $\kap_n\downarrow0$ so these exponents at
$\kap_n$ exceed $-1/n$. Since the distance of the trace to $K$ is
positive almost surely, choose $u_n>0$ such that
\[
 B_n=\{\eta:\ d(a,\eta)\le 1/n,\quad d_H(\eta,K)\ge u_n\}
\]
retains at least half this probability at $\kap_n$. Here $d_H(\eta,K)$
means the distance to the compact family in the Hausdorff metric.
In the strict space $B=\bigcup_n B_n$ is closed because only finitely many
members can occur near any given strict loop. Its rate infimum is at
least one, but $\limsup_{\kap\downarrow0}\kap\log P_\kap(B)=0$.
The same sets work for the stronger oriented topology. In fact a
different rate on the strict space cannot repair this failure.
At each point outside $K$ there is a neighborhood with closure in
the enlarged trace space disjoint from $K$. Its probability has
upper exponent at most $-1$, by the enlarged LDP. Any proposed
lower bound on strict open sets thus forces cost at least one there.
\end{proof}

\Needspace{9\baselineskip}
\begin{cor}[The Cost of a Partition]\label{partition}
For a fixed label vector $\s$ consistent with the anchors,
\[
 -\lim_{\kap\downarrow0}\kap\log P_\kap\{\text{labels}=\s\}
     =c_\s:=\min_{\eta:(\eta,\s)\in\cX}\IL(\eta).
\]
The minimum is finite. It vanishes precisely when the two sets of
images under $z\mapsto1/z$ lie in the two opposite closed
half-planes of some line.
Conditioning on that partition subtracts $c_\s$ from the joint
rate on its section.
\end{cor}
\begin{proof}
The section is both open and closed. In the inverted plane a smooth
compactly supported diffeomorphism can place any finite list on its
prescribed sides of a line. Move the points one at a time along smooth
arcs avoiding the other finitely many points, using vector fields
supported in thin tubes. The inverse image of the line agrees with it
near infinity and gives a smooth loop of finite energy after inversion
\cite{rw}. Compactness gives the minimum. Zero energy characterizes
generalized circles \cite{rw,w}, so the assertion follows including
all equality cases by Lemma~\ref{move}. The conditional assertion
follows by dividing the two bounds by the section probability.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\t in {0/{Zero cost},4.5/{Positive cost}}{
 \draw[steel!65] (\x-1,-.77) rectangle (\x+1,.77);
 \node[ink] at (\x,-1.27) {\t};
}
\draw[sea,thick,dashed] (0,-1.02)--(0,1.02);
\draw[steel,dashed] (3.5,-.77)--(5.5,.77) (3.5,.77)--(5.5,-.77);
\foreach \x/\y in {-1/.77,-1/-.77,3.5/.77,5.5/-.77}{
 \fill[sea] (\x,\y) circle (3pt);
}
\foreach \x/\y in {1/.77,1/-.77,3.5/-.77,5.5/.77}{
 \draw[brick,thick,fill=white] (\x,\y) circle (3pt);
}
\end{tikzpicture}
\caption{Two partitions after inversion. Solid and open points have
opposite labels. On the right both diagonals have the same midpoint.
A weak separator would have to contain both diagonals.}
\label{fig}
\end{figure}

\section{Heavy Insertions Before Cutting}\label{sphere}
\subsection{The Zero Mode and the Area}
We now turn to the second probability law. All changes of measure in
this section take place on the sphere alone. In the conventions of
\cite[(2.1)--(2.7), (2.13)--(2.18)]{lrv}, the unshifted Liouville
field in the plane is $X+c+(Q/2)\log g$. The prior density in the
constant is $e^{-2Qc}\dd c$. Regularized vertex operators of orders
$\alpha_j$ supply $e^{\sum\alpha_j c}$. For the centered Gaussian,
exponential tilting at smooth averages $X_{\rho}(p_j)$ translates
$X$ by
\[
           \sum_j\alpha_j\operatorname{Cov}(X,X_\rho(p_j)).
\]
The cross terms in the Gaussian normalization and the deterministic
vertex factors depend only on the prescribed positions, the orders and
the regularization. They cancel from probabilities. This calculation
is a Gaussian identity at positive cutoff. We use the limiting
probability formula \cite[(2.18)]{lrv}, without asserting absolute
continuity of a GFF shifted by a point pole. Equivalently, the
translated scaled background tends to $S$ and the Wick area gains
the factor $e^S$. The regularized passage is also justified below.

For $t=\gamma c$ in the translated representation, the exponent
and the Jacobian are
\[
 (\textstyle\sum\alpha_j-2Q)c=(\delta-\kap)t/\kap,\qquad
              \dd c=\gamma^{-1}\dd t .
\]
The last scalar drops out of probabilities. With
$s_\gamma=(\delta-\kap)/\kap>0$ the substitution $A=e^t R_\gamma$
in \eqref{weight} gives exactly
\begin{equation}\label{gamma}
 R_\gamma^{-s_\gamma}\,\PP_X(\dd X)
               A^{s_\gamma-1}e^{-\Lambda A/\kap}\dd A .
\end{equation}
In particular its mass is
$\E R_\gamma^{-s_\gamma}\Gamma(s_\gamma)(\kap/\Lambda)^{s_\gamma}$.
Under the probability law, $X$ has density
$R_\gamma^{-s_\gamma}/\E R_\gamma^{-s_\gamma}$ relative to the GFF
and independently $A$ is Gamma with shape $s_\gamma$ and rate
$\Lambda/\kap$. Then $t=\log(A/R_\gamma)$. In the notation of
\cite[(2.13),(2.18)]{lrv} we have
$R_\gamma=e^{\kap c_0/2} Z_0$ and $A=e^a$. These two factors explain
both the deterministic shift $-\kap c_0/2$ of $t$ in that representation
and the power $A^{-1}$ in \eqref{gamma}. In particular the interaction
is charged once on the whole sphere.

\subsection{The Field and Area Before Tilting}
In the rest of this section $\PP_X$ denotes the original Gaussian law.
Use smooth positive probability averages $J_h$ in round balls of
radius $h<1/4$, rotationally invariant with densities bounded by
$C h^{-2}$. Put $J_0=\id$ in expressions with distinct points.
The covariance $G_{h,k}$ of $J_h X,J_k X$ satisfies
\begin{equation}\label{smooth}
 -C\le G_{h,k}(z,w)\le C+\log^+(1/d(z,w)),\qquad
 G_{h,k}\longrightarrow G \quad(z\ne w).
\end{equation}
Indeed $G$ differs from $\log(1/d)$ by a bounded function. For
$d(z,w)>4\max(h,k)$ compare distances. Otherwise integrate first
against the larger average, of radius $l=\max(h,k)$, using the
bound $C u^2$ on the mass of a ball of radius $ul$.
The same proof works for fixed smooth coordinate mollifiers on
compact subcharts. Since $\max_j\chi_j<2$, there is $p>1$ with
$e^S\in L^p(\dd A_g)$. The analogous regularized insertion densities
are dominated by $C e^S$ by the same estimate.

\begin{lemma}[Gaussian Field and Weighted Chaos]\label{gauss}
Under $\PP_X$, $(\gamma X,M_\gamma)$ satisfies a good LDP with cost
$D(v)$ at $(v,e^{S+v}\dd A_g)$ for $v\in V$, and infinity elsewhere.
\end{lemma}
\begin{proof}
The round Green kernel solves
$-\Delta_gG(\cdot,w)=2\pi(\delta_w-1/(4\pi))$ with zero mean,
where the constant is a density with respect to round area. Thus the
Cameron--Martin norm squared is $2D$. In a real orthonormal eigenbasis
of the positive Laplacian the nonconstant eigenvalues $\lambda_j$
grow comparably to $j$ and the field coefficients have variance
$2\pi/\lambda_j$. This realizes $X$ in $H^{-1}$ and gives the usual
Gaussian LDP with good cost $D$ \cite[Theorem~1.1]{baldi}.

We detail the approximation of the measure. Set $p'=p/(p-1)$.
Choose $b>0$ with $b^2p'<2$. For bounded continuous $f$ put
\[
 Z_{b,h}(f)=\int f e^S
        \exp\{bJ_h X-\tfrac12b^2 G_{h,h}(z,z)\}\dd A_g .
\]
Mixed second moments have kernel $e^{b^2G_{h,k}(z,w)}$.
By \eqref{smooth} and H\"older, a common integrable majorant,
including both weights, is
$C e^{S(z)+S(w)}(1+d(z,w)^{-b^2})$.
Hence the variables converge in $L^2$ to $Z_{b,0}(f)$ by expansion
of the squared difference. The mixed estimate with local mollifiers
identifies the Wick limit, by exhaustion and the same first moment
bound. These assertions hold at every smaller coupling, and with
regularized weights tending to $e^S$ by dominated convergence.

For $0<\gamma<b$, the Gaussian Mehler operator with correlation
$\gamma/b$ sends each Wick exponential at $b$ to the one at $\gamma$
and leaves $e^S$ unchanged. Gaussian hypercontractivity
\cite[\S1]{nelson} gives
\[
 \norm{Z_{\gamma,h}(f)-Z_{\gamma,0}(f)}_{1+b^2/\kap}
     \le \norm{Z_{b,h}(f)-Z_{b,0}(f)}_2 .
\]
This follows first on finite Gaussian coordinates and then by $L^2$
approximation and the same contraction. Markov's inequality makes
the error exponentially negligible, in the sense that for every
$\xi>0$ its upper $\kap\log$ probability of exceeding $\xi$ tends
to $-\infty$ as $h\downarrow0$. At fixed $h$ the deterministic factor
$e^{\kap(c_0-G_{h,h}(z,z))/2}$ tends uniformly to one. Omitting it
changes a test integral by at most $o_h(1)\exp(C_h\norm{\gamma X}_{H^{-1}})$,
where the little $o$ is as $\gamma\downarrow0$ with $h$ fixed.
Fernique's theorem makes this error negligible at every exponential
level. A countable dense family of tests in the unit ball of continuous
functions, including $1$, with summably weighted truncated differences,
metrizes weak convergence and needs only finitely many tests at each
positive tolerance.

The continuous approximations on the Gaussian space are therefore
$v\mapsto (v,e^{S+J_hv}\dd A_g)$. On a bounded Dirichlet ball of $V$
the averages converge to $v$ uniformly in $L^2$ norm by compactness
and $L^2$ contraction. The Moser--Trudinger inequality on the sphere
bounds the integrals of $e^{a|v|}$ for every fixed $a$ on such a
ball, and Jensen gives the same for the averages. Thus their
exponentials converge uniformly in $L^{p'}$ norm by uniform
integrability. H\"older gives the deterministic approximation on each
Gaussian sublevel. The extended contraction argument below yields
the result.
\end{proof}

\lead{Approximation principle.}
We record the argument used here and below. Suppose the inputs have
a good LDP with cost $I$, the approximating maps are continuous and
converge uniformly on each $\{I\le L\}$ to a map $T$, and their outputs
approximate the actual observations with the exponential error just
described. For a closed set disjoint from $T\{I\le L\}$, compactness
gives positive distance to that image. The inverse images of a sufficiently
small closed enlargement under all sufficiently good approximations
miss $\{I\le L\}$. Choose one for which the error also costs more than
$L$. This proves the upper bound upon increasing $L$. For a ball about
$T(x)$ with $I(x)<\infty$, use an approximation taking $x$ into the
concentric half-ball and subtract an error with cost strictly greater
than $I(x)$. This proves the lower bound. Uniform convergence and
compactness show that the rate has compact sublevels $T\{I\le L\}$.
One may retain the input throughout.

\subsection{Control of the Inverse Power}
\begin{lemma}[Small Masses]\label{inverse}
For every fixed $a>0$, uniformly for small $\gamma$,
\[
                 \E R_\gamma^{-a/\kap}\le\exp(C_a/\kap).
\]
The same estimate holds for the regularized insertion densities.
\end{lemma}
\begin{proof}
Choose a smooth probability density $\varphi$ in an open patch
avoiding the marks. Uniformly $R_\gamma\ge cZ$ with $c>0$ and
$Z=\int\varphi\mathopen{:}e^{\gamma X}\mathclose{:}\dd A_g$. We give a finite Gaussian
proof of the lower tail estimate so the dependence on $a/\kap$
is explicit.

At positive smoothing radius first use a finite probability quadrature
with weights $\omega_i$. Represent the field averages by
$b_i\cdot\xi$ for standard Gaussian $\xi$ of finite dimension, and
write $K_{ij}=b_i\cdot b_j$,
$W_i(\xi)=\exp(\gamma b_i\cdot\xi-\kap K_{ii}/2)$ and
$Z_h=\sum\omega_iW_i$. For $l>0$ the probability tilted by
$e^{-lZ_h/\kap}$ has finite entropy relative to the standard Gaussian.
By the Gaussian transport inequality \cite{tal} we may couple a
sample $\xi'$ from that law to $\xi$ so that
$\E|\xi'-\xi|^2/2$ is at most this entropy. The Gibbs identity gives,
with $u=\gamma(\xi'-\xi)$,
\[
 -\kap\log\E e^{-l Z_h/\kap}
 \ \ge\ \E\{l Z_h(\xi')+|u|^2/2\}.
\]
For any $q>0$ use $l e^y\ge q(1+\log(l/q)+y)$ at $y=b_i\cdot u$,
multiply by $\omega_iW_i(\xi)$ and sum. Completing the square in $u$
and using $\E W_iW_j=e^{\kap K_{ij}}$ gives the lower bound
\[
 q(1+\log(l/q))-\frac{q^2}{2}
    \sum_{i,j}\omega_i\omega_j K_{ij}e^{\kap K_{ij}}.
\]
First refine the quadrature at fixed $h$. The absolute value of the
limiting sum is bounded uniformly in $h$ by \eqref{smooth}, since
$(1+|\log d|)(1+d^{-1/2})$ is integrable against the product patch
density for $\kap<1/2$. Let $h\downarrow0$ by the Wick $L^2$ estimate
and bounded convergence of the Laplace transforms. The result is
\[
       -\kap\log\E e^{-lZ/\kap}
               \ge q(1+\log(l/q))-Cq^2 .
\]
For $m=a/\kap$ use
$\E Z^{-m}=\kap^{-m}\Gamma(m)^{-1}\int_0^\infty
l^{m-1}\E e^{-l Z/\kap}\dd l$ by Tonelli. Below one bound the integral
by $1/m$. Above one take $q>a$ to bound it by
$e^{C_q/\kap}\kap/(q-a)$. Stirling's formula bounds the prefactor
by $e^{C'_a/\kap}$. This proves the estimate and positivity.
\end{proof}

At fixed sufficiently small $\gamma$ the same argument works for
any fixed negative moment, by choosing $q$ as large as needed.
Consequently the regularized masses converge in $L^2$ by the
mixed estimate and their inverse powers in \eqref{gamma} are uniformly
integrable. The translated backgrounds converge also in $L^2(\dd A_g)$
by the logarithmic bounds. This justifies removing the vertex smoothing
in the normalized translated law. All ensuing random-field constructions
use this law, after removal of that smoothing.

\begin{proposition}[The Marked Sphere With Its Area]\label{ambient}
Under \eqref{weight}, $(\gamma X,M_\gamma,t)$ has good rate
$\cA(v,t)-m_*$ at $(v,e^{S+v}\dd A_g,t)$ and infinity elsewhere.
\end{proposition}
\begin{proof}
First tilt the law of Lemma~\ref{gauss} by $R_\gamma^{-s_\gamma}$.
On $e^{-L}\le R_\gamma\le e^L$ the scaled logarithm of the tilt
converges uniformly to $-\delta\log R$. Finite subdivisions of this
interval give the upper bound on closed sets and the lower bound
at every interior finite-cost point, using continuity of total mass.
Above $e^L$ the weight is at most $e^{-\delta L/(2\kap)}$ for small
$\kap$. Below $e^{-L}$ the integral is bounded by
$e^{-L/\kap}(1+\E R_\gamma^{-(\delta+1)/\kap})$ by Lemma~\ref{inverse}.
Let $L$ increase and use the whole space for the normalizer. The
resulting rate is $D(v)+\delta\log R(v)$ minus its minimum.
Indeed $R(v)\ge4\pi$ by Jensen and the zero means of $S,v$, so that
the sublevels are compact by the continuity on Dirichlet balls already
proved.

Independently the Gamma variable in \eqref{gamma} has rate on $A>0$
\begin{equation}\label{arearate}
       J(A)=\Lambda A-\delta-\delta\log(\Lambda A/\delta).
\end{equation}
Stirling's formula gives the density exponent locally uniformly.
The upper tail follows from the exponential moment with parameter
$\Lambda/(2\kap)$, and the lower from
$\PP\{A\le u\}\le e^{1/\kap}(1+1/(\Lambda u))^{-s_\gamma}$
by the negative exponential moment with parameter $1/(\kap u)$.
Thus both tails can be removed at arbitrarily high cost. On the
positive mass space the substitution $t=\log(A/R)$ is continuous.
No finite-cost point has mass zero and the preceding tail estimates
justify the restriction. Adding the two independent costs cancels
$\delta\log R(v)$ and gives precisely \eqref{action} after centering.
\end{proof}

\section{Pullback to the Two Disks}\label{pullback}
\subsection{Coordinates and Distortion}
For a compact set $K\subset\Sph$ put
$B(K)=\int d(x,K)\dd A_g(x)$. Along a based simple loop the
function $B(\eta[0,t])$ is continuous and strictly decreasing until
completion because every strictly larger initial set decreases the distance
on a nonempty open set. Use the two times at which one third and
two thirds of the total drop have occurred. Together with the root
the corresponding points depend continuously on $\eta$ for $d_F$.
Indeed after uniform reparametrization the distance integrals on
initial sets converge uniformly, and their strictly monotone limit
identifies both inverse values. Send $1,e^{2\pi i/3},e^{4\pi i/3}$
to this triple in traversal order on the left and reverse the two
nonroot points on the right. This defines $F_i$ uniquely by the
Jordan extension theorem.

These maps are continuous in the uniform spherical metric. Locally
in $\eta$ put a point of the opposite component at infinity,
normalize first at a common interior point and apply the Rad\'o
theorem on uniformly parametrized Jordan boundaries \cite{pom}.
The three inverse boundary points then converge by compactness
and injectivity of the limit, so the required disk automorphisms
converge. This choice avoids normalizing at a marked interior
point which may reach the seam at finite cost. The same argument proves continuity of the recorded
preimages $w_p$ with fixed labels, even at contact. The spherical
conformal radii $r_p$ are continuous as well. At a contact, in the
same bounded chart Koebe's quarter theorem bounds the Euclidean
conformal radius by four times the distance to the boundary.
The round density factor there stays bounded and that distance tends
to zero. For an interior preimage the complex derivative in local
coordinates also varies continuously.

Fix a converging sequence of these disk maps including its limit.
The following bounds are uniform on that sequence, and hence hold
with uniform constants on compact families. In a common bounded
chart, the derivative at the center is bounded above and away from
zero. Put $\tau_z=1-|z|$. Koebe's distortion and growth estimates
give
\begin{align}
 c\tau_z&\le |F'(z)|_g\le C\tau_z^{-3},\nonumber\\
 d(F(z),F(w))&\ge c\tau_z^2 |z-w| .\label{koebe}
\end{align}
For the second estimate move $z$ to the center. The lower bound
is a constant times
$(1-|z|^2)|F'(z)|\,|(w-z)/(1-\bar z w)|$ in bounded plane
coordinates. The round and plane distances there are comparable.
In particular for any fixed $p$,
\begin{equation}\label{pole}
 d(F(z),p)\ge c\tau_z^2
 \begin{cases}
 |z-F^{-1}(p)|,&p\in F(\D),\\
 1,&p\notin F(\D).
 \end{cases}
\end{equation}
Use the nearest boundary distance in the second case, with the
spherical chart chosen as above. The logarithms of the right sides
are uniformly bounded in all finite $L^p(\D)$ norms since a translated
logarithm is uniformly integrable to any fixed finite power there.
Local convergence off a finite set and uniform integrability now give
continuity into $L^2(\D)$ of
\begin{equation}\label{detcont}
                 S\circ F,\qquad \log|F'|_g .
\end{equation}
In particular a pole approaching the circle cannot be treated by
assuming a uniform lower bound on its distance to the seam.

\subsection{An Estimate for the Rough Field}
Even for a fixed straight seam the restriction of general elements of
$H^{-1}$ to $E$ is discontinuous. In a flat patch along $y=0$ take
$\partial_y(\psi(x)\rho(y/h))$ with smooth compactly supported factors,
$\rho(0)=1$ and $\psi\ne0$. Its ambient $H^{-1}$ norm is $O(\sqrt h)$.
Testing on $y>0$ against $\psi(x)$ times a smooth cutoff equal to one
near $y=0$ gives $-\int\psi^2$ for small $h$. Multiplication by smooth
coordinate densities does not affect this obstruction.

\begin{lemma}[Uniform Gaussian Pullback]\label{gausspull}
For each of the disk maps $F$, the smooth pullbacks $(J_hX)\circ F$
converge in $L^2(\PP_X;E)$ to a centered Gaussian denoted $X\circ F$.
For
\[
  e_h(F)=\E_X\norm{X\circ F-(J_hX)\circ F}_E^2
\]
the functions $e_h$ are continuous for fixed $h>0$ and tend to zero
uniformly on every compact family as $h\downarrow0$. For $v\in V$,
\begin{equation}\label{CM}
 \norm{v\circ F-(J_hv)\circ F}_E\le\sqrt{2D(v)e_h(F)}.
\end{equation}
Under the independent loop and the tilted law \eqref{weight}, for
each $\xi>0$ and either $i$,
\begin{equation}\label{superpull}
 \lim_{h\downarrow0}\limsup_{\gamma\downarrow0}\kap\log\PP
 \{\gamma\norm{X\circ F_i-(J_hX)\circ F_i}_E>\xi\}=-\infty.
\end{equation}
\end{lemma}
\begin{proof}
Use real orthonormal Neumann eigenfunctions $b_j$ of $L^2(\D)$ with
eigenvalues $\ell_j\ge0$, including the constant. The norm on the
full dual is given by the weights $(1+\ell_j)^{-1}$. For a centered
smooth Gaussian field with covariance kernel $K$ on $\D^2$,
\begin{equation}\label{hs}
 \E\norm{Z}_E^2
  =\sum_j\frac{\langle K,b_j\otimes b_j\rangle}{1+\ell_j}
  \le\Big(\sum_j(1+\ell_j)^{-2}\Big)^{1/2}\norm K_{L^2(\D^2)}.
\end{equation}
This is Bessel's inequality and the eigenvalue growth in dimension
two. The same calculation applies to continuous bounded sample
fields with continuous covariance by Tonelli.

For the difference of two regularizations the covariance is the
alternating sum of four kernels $G_{h,k}(F(z),F(w))$. Each is
bounded in absolute value, uniformly along any convergent sequence
of maps, by
\[
             C+2|\log\tau_z|+\log^+(1/|z-w|)
\]
by \eqref{smooth} and \eqref{koebe}. This majorant belongs to
$L^2(\D^2)$. Even for moving maps converging to a disk map, at
$z\ne w$ the four terms have the same limit as both radii go to zero.
Dominated convergence and \eqref{hs} give the Cauchy assertion
uniformly on compact families by the subsequence criterion.
Keeping one radius positive gives continuity of $e_h$ by the same
argument, using the continuous extension of the linear sum in
\eqref{hs} to $L^2$ kernels. The construction is intrinsic on interior
tests by change of variables there. The full dual version is fixed
by testing with interior cutoffs tending to one. For each fixed smooth
test the variance of the omitted collar pairing tends to zero by
the same integrable covariance bound. A countable eigenbasis
therefore determines this version, including tests with nonzero
trace. Measurability for a random independent map follows by taking
limits in probability of the jointly measurable approximations.
More explicitly, integrate the conditional Cauchy probabilities,
bounded by one, over the map law and take an almost surely convergent
subsequence. For almost every map its conditional limit is the
one just constructed.

The Cameron--Martin operator of the difference is the limit of the
deterministic differences on $V$ in Hilbert--Schmidt norm into $E$.
Indeed, expanding $X$ in independent standard normals times an
orthonormal basis for the norm $\sqrt{2D}$, the squared norm of
that operator equals the left side of \eqref{hs} for the difference.
For a deterministic $v$ the limit is ordinary composition. On compact
subdisks use local $L^2$ convergence. To exclude an extra boundary
functional, note that $v\circ F$ is in $H^1(\D)$ by conformal
invariance of Dirichlet energy and control of its mean on a compact
subdisk. In detail, on concentric disks of radii $1/2<r<1$ Poincar\'e
with average on the half disk has a uniform constant, by scaling
and comparison of the two averages. Let $r\uparrow1$. Applying
this estimate to $J_hv-v$, which tends to zero in $H^1(\Sph)$,
gives convergence on the full disk. Here one may choose the rotational
averages as normalized smooth radial kernels. They commute with the
round Laplacian, are $L^2$ contractions and converge strongly also
in $H^1$ by spectral approximation. The operator norm is bounded
by its Hilbert--Schmidt norm, proving \eqref{CM}.

For a Hilbert Gaussian $Z$ with $\E\norm Z^2\le u$, $u>0$, diagonalizing
the covariance gives $\E\exp(\norm Z^2/(4u))\le e^{1/2}$, by
$-\log(1-y)\le2y$ on $[0,1/2]$. Consequently on $\{e_h(F_i)<u\}$
the conditional Gaussian error probability is bounded by
$e^{1/2-\xi^2/(4u\kap)}$.
For each $L$ and all sufficiently small $h$, the closed exception
$\{e_h(F_i)\ge u\}$ misses the whole loop sublevel $\{\IL\le L\}$
by compactness. Theorem~\ref{loop} bounds its exponent by $-L$. This order of limits
requires a closed exception at each fixed $h$. It does not require
a common distortion constant over all SLE samples.

Finally use \eqref{gamma}. For an event $B$ depending on the loop
and $X$, Cauchy--Schwarz gives
\begin{equation}\label{tiltbound}
 \PP_{\rm tilted}(B)\le
 \frac{(\E_X R_\gamma^{-2s_\gamma})^{1/2}}{\E_X R_\gamma^{-s_\gamma}}
                  (\PP_X\otimes P_\kap)(B)^{1/2}.
\end{equation}
The fraction is at most $e^{C/\kap}$ by Lemma~\ref{inverse} and
$\E R_\gamma^{-s_\gamma}\ge(\E R_\gamma)^{-s_\gamma}$ with bounded
first moments. Taking $L$ arbitrarily large and $u$ arbitrarily small
proves \eqref{superpull}. No supremum over a random family of Gaussian
fields has been taken.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Area and the Joint Principle}
\begin{lemma}[Area in Disk Coordinates]\label{area}
The measures $m_{\gamma,i}$ in \eqref{observables} are the flat quantum
areas of $U_{\gamma,i}$ in the interiors, extended by zero to the
boundary. They account for all of $\mu_\gamma$ almost surely.
At finite-cost inputs restriction and transfer of the ambient area
to the two disks are continuous for the stated topologies.
\end{lemma}
\begin{proof}
Fix a chart $F$ and a compact subdisk. For Euclidean circle averages
of $X\circ F$ at radius $h$ the variance is
\[
   \log(1/h)+c_0-\log|F'(z)|_g+o(1).
\]
Indeed use \eqref{kernel}, the local expansion of $F$ and the zero
mean of $\log|e^{i\theta}-1|$ on the circle. The expansion of the
distance quotient is uniform including arbitrarily close pairs by
holomorphicity and nonvanishing derivative on a slightly larger
subdisk. Change plane coordinates around any image of infinity.
It follows that the flat convention $h^{\kap/2}\exp((U_{\gamma,i})_h)$
gives, relative to Wick chaos of the composed Gaussian, the factor
\begin{equation}\label{jac}
 e^{t+S\circ F}\,|F'|_g^{\,2+\kap/2}
       e^{\kap c_0/2}|F'|_g^{-\kap/2}
        = e^{t+S\circ F+\kap c_0/2}|F'|_g^2 .
\end{equation}
On compact sets away from poles the Wick limit is the transported
one with the ordinary change of reference area. For example the
mixed second moment argument from Lemma~\ref{gauss} applies with
the images of small circles since on a compact subdisk the map is locally
bi-Lipschitz and a radius-$h$ image circle gives mass at most $Cu$
to a ball of radius $uh$. This also gives the logarithmic majorant
at the preimages of the poles. The exponentiated averaged backgrounds
there are bounded by a constant times the corresponding integrable
power weights, so the same $L^2$ argument or first-moment exhaustion
includes them. All these identifications are first under the Gaussian
law at fixed $t$, then under \eqref{weight} by absolute continuity in
$(X,t)$. Exhaust the open disk by compact sets.

The rooted trace has zero spherical area almost surely, as used
before Lemma~\ref{angles}. Independence and the first moment of
$M_\gamma$ give zero mass to the trace by Tonelli, and the same
holds after the tilt. At finite rate the trace is a quasicircle of
zero area (indeed a rectifiable Weil--Petersson curve \cite{rw,w}).
The limiting area is absolutely continuous. If curves, labels, maps
and ambient measures converge to such data, the mass of a shrinking
closed neighborhood of the limiting seam has vanishing upper limit
by the closed-set bound for weak convergence. Off a fixed neighborhood,
side membership stabilizes and the inverse maps converge uniformly
on compact subsets by forward convergence and injectivity. Testing
against any continuous function on $\overline\D$, with a continuous
cutoff away from the seam, gives the asserted continuity. The same
argument with increasing interior cutoffs gives Borel measurability
of restriction and transport for arbitrary finite measures.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{joint}]
By independence combine Theorem~\ref{loop} with
Proposition~\ref{ambient}. To recall the product argument, for a closed
set disjoint from a sum sublevel of height $L$ first discard the
exteriors of small open neighborhoods of each marginal $L$-sublevel.
Their costs are at least $L$. On the compact product of sublevels,
cover points outside the closed set by rectangles missing it.
At points in the set, lower semicontinuity permits rectangles on
whose respective closures the two rate infima sum to more than $L$.
Use a finite subcover, which covers a sufficiently small neighborhood
of the compact product. Independence and the two upper bounds finish
the argument. Open rectangles give the lower bound.

Attach the maps and marked data continuously. Attach the cut fields
first with $(J_h\gamma X)\circ F_i$ in place of $\gamma X\circ F_i$
and coefficient $2$ in place of $2+\kap/2$. These are continuous
maps by \eqref{detcont} and smooth averaging. On joint sublevels the
Dirichlet norms are bounded by the proof of
Proposition~\ref{ambient}, so \eqref{CM} gives uniform deterministic
convergence. The random errors vanish at every exponential level
by \eqref{superpull} and a union bound over the two disks. The
remaining coefficient error is bounded by
$(\kap/2)\norm{\log |F_i'|_g}_{L^2}$. For every $L$ the norm has a
finite maximum on the loop sublevel of height $L$, so the probability
of exceeding any larger fixed bound has upper exponent at most $-L$
by continuity. This proves the required estimate for the coefficient.
Apply the approximation principle after Lemma~\ref{gauss}.

Finally attach both area measures by Lemma~\ref{area}.
For a measurable map continuous at all finite-rate points one can
close the inverse image of a closed set without adding any
finite-rate points. For open sets use continuity at each
finite-rate point of the inverse image. Compactness of the images
of sublevels gives goodness. This proves \eqref{cost}, including
contacts. The sphere data determine $v$ and $t$ uniquely by taking
the mean of $Y-S$. Even with only the loop and the two fields these
parameters are determined at finite cost by inverting the two charts
off the null seam.
\end{proof}

\section{Consequences and Limits of the Comparison}\label{conseq}

\subsection{A Check on the Changes of Measure}
For a fixed assignment $\s$ and total area $A>0$, the contracted rate
is exactly $c_\s+J(A)$. In fact the two coordinates are independent
at each $\gamma$ by \eqref{gamma}. For four marks of order $5/4$,
$\delta=1$. At $\Lambda=1$ prescribing total area two adds $1-\log2$
to the partition cost. This value would change under a second area
penalty on the two disks. The following table collects the factors
before normalization.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.30\linewidth}X@{}}
\toprule
Operation & Factor or transformation\\
\midrule
Stop the rooted loop & $b_\kap r^{d_\kap-2}|u-v|^{1-8/\kap}$ against the whole-plane initial law.\\
Integrate the initial arc & $C_\kap r^{d_\kap-2}$ times the probability \eqref{gap} and the chordal kernel for the mapped remainder.\\
Impose anchor sides & Divide the restricted loop measure by $N_\kap(\cX)$. No assumption on the exponential scale of $C_\kap$ is needed.\\
Insert the fixed marks & Shift the scaled Gaussian by $S$ and replace the constant term by $(\delta-\kap)t/\kap$.\\
Integrate the constant & $R_\gamma^{-s_\gamma}$ on the field and an independent Gamma total area, as in \eqref{gamma}.\\
Read the two fields & Add $\gamma Q\log|F_i'|_g$. The Wick correction leaves the ordinary area Jacobian \eqref{jac}.\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Vertex Factors and Random Preimages}
Consider a single fixed off-seam pole in a plane chart and write
$p=F(w)$, $d_0=|F'(w)|$ in that chart. For the unscaled plane
field $\phi$, the field in the disk is $\phi\circ F+Q\log|F'|$.
The comparison of a disk vertex at radius $h$ and a sphere vertex
at radius $d_0h$ gives the primary factor
\begin{equation}\label{vertex}
             d_0^{\alpha Q-\alpha^2/2}=d_0^{2\Delta_\alpha},
 \qquad
 -2\kap\Delta_{\chi/\gamma}
              =\chi^2/2-2\chi-\kap\chi/2 .
\end{equation}
Here the factor is disk over plane. The inverse factor expresses
a plane insertion by a disk insertion. To verify this convention,
use circle normalization $h^{\alpha^2/2}e^{\alpha\phi_h}$.
The deterministic field addition contributes $d_0^{\alpha Q}$ and
the radius quotient gives $d_0^{-\alpha^2/2}$. This comparison
concerns insertions under integration. For a fixed loop the image
circle and the radius-$d_0h$ circle have the same variance expansion
up to $o(1)$ by the argument of Lemma~\ref{area}. Cross covariances
at distinct points have the same limits. Gaussian translation against
bounded continuous field tests gives the same limiting shifted field
because the two averaged logarithmic potentials converge in $L^2$ and have
the same integrable exponential majorant up to a fixed constant.
The proof of Lemma~\ref{inverse} on a patch off all marks then gives
uniform integrability of the inverse mass at fixed $\gamma$.
Thus the comparison persists with the sphere interaction and after
the constant integral. This argument is pointwise in the loop,
with no assertion of a uniform bound on $d_0^{\pm 2\Delta_\alpha}$.

In the probability problem here we already used the sphere insertions.
Conditional on the loop the fields in \eqref{observables} are their
pushforwards. Multiplication of the loop law by a product of the
inverse factors in \eqref{vertex} would change this experiment.
Likewise the preimages have conditional point masses once the loop
is given. No integration over their locations, and hence no area
Jacobian for sampling those locations, occurs. The distinction is
especially important near the seam.

\subsection{The Rate in Cut Coordinates}\label{classical}
The same derivative coefficient can be checked directly on the
finite-rate graph, including the sign with which it enters a cost.
Choose a rotation of the round sphere making all marks and the loop
finite in the plane. This calculation is for one deterministic
configuration at a time. Write $Y^0=S+\log g$, $Y^{\rm flat}=Y^0+v+t$ in
that plane.
Let $f:\D\to\Omega$ and $k:\D^*\to\Omega^*$ map to the bounded
and unbounded components, with $k(\infty)=\infty$. These are
alternative charts for the same cut. For $Z$ on the plane set
\[
 U(Z)=Z\circ f+2\log|f'|,\quad V(Z)=Z\circ k+2\log|k'|,\quad
 D_B(Z)=\frac1{4\pi}\int_B|\nabla Z|^2\dd^2 z .
\]
Use $\bar Z_\rho(p)$ for the circle mean about $p$ at radius
$\rho$, and $\bar Z$ for the trace mean on $\T$. Define the common
counterterm
\begin{align}
 T_{\rho,R}(Z)={}&\sum_j\left(-\chi_j\bar Z_{\rho_j}(p_j)
              +\tfrac{\chi_j^2}{2}\log(1/\rho_j)\right)
             +4\bar Z_R(0)+8\log R .\label{ct}
\end{align}
Near each pole write $Y^{\rm flat}=\chi_j\log(1/|z-p_j|)+H_j$ and near
infinity write $Y^{\rm flat}=-4\log|z|+H_\infty$, with $H_j,H_\infty$ in
$H^1$ in local coordinates. Clip only the displayed logarithms
at $\rho_j$ and $R$, leaving each remainder unchanged. Call the
result $Z_{\rho,R}$.

\begin{proposition}[Compensated Actions at Contact]\label{seam}
For every finite-cost configuration the rate \eqref{cost} equals
\begin{align}
 \lim_{\rho\to0,\,R\to\infty}\Big\{&
 D_\D(U(Z_{\rho,R}))+D_{\D^*}(V(Z_{\rho,R}))
       +2\overline{U(Z_{\rho,R})}-2\overline{V(Z_{\rho,R})}
       +T_{\rho,R}(Y^{\rm flat})\Big\}\nonumber\\
 &\hspace{15mm}+\Lambda e^t R(v)-B_*,\label{compensated}
\end{align}
where $B_*$ is the minimum of the finite-part plane action defined
below. The formula also holds with a pole on the loop, including
at the root. If all poles are off the loop it reduces to
\begin{equation}\label{intrinsic}
 \mathcal S_{\D}(U(Y^{\rm flat}))+\mathcal S_{\D^*}(V(Y^{\rm flat}))
        +\sum_j(2\chi_j-\chi_j^2/2)\log d_j-B_* ,
\end{equation}
where $d_j$ is the absolute derivative of $f$ or $k$ at the
appropriate preimage.
\end{proposition}
\begin{proof}
For $B=\C,\D,\D^*$ the action $\mathcal S_B$ is the limit of the
excised $D_B$ plus the terms in \eqref{ct} local to that chart,
using its own poles and radii and keeping the infinity term only
in unbounded charts. Add $\Lambda\int_B e^Z\dd^2z$ and add
$0,2\bar Z,-2\bar Z$, respectively. Use the disk definition only
for interior poles in that chart. The constant $B_*$ is
$\min_{v,t}\mathcal S_{\C}(Y^0+v+t)$ for the fixed ambient data.

For a pole of order $\chi$ and an $H^1$ remainder $H$, the cross
term of the energy on a concentric annulus of radii $\rho,r_0$
is $\chi(\bar H_\rho-\bar H_{r_0})$ by radial integration and density.
The pure energy is $(\chi^2/2)\log(r_0/\rho)$. Both moving terms
cancel in the subtraction. At infinity the cross term is
$-4(\bar H_R-\bar H_{R_0})$ and the pure term is $8\log(R/R_0)$.
This proves existence, continuity in the regular part and equality
of excised and clipped energies up to an error tending to zero,
since the leftover regular energy in the clipped regions vanishes.
For smooth $h=v+t$, integration by parts gives
\[
 \frac1{2\pi}\int_{\C}\nabla Y^0\cdot\nabla h
 =\sum_j\chi_j h(p_j)-\delta t-4h(\infty).
\]
Indeed the plane distribution $-\Delta Y^0$ is the sum of the
masses $2\pi\chi_j$ and the density $-\delta g/2$, and the outer
flux is $-8\pi$. The point evaluations cancel with \eqref{ct}.
Density, the preceding annular calculation and exponential integrability
then give
\[
     \mathcal S_{\C}(Y^{\rm flat})-B_*=\cA(v,t)-m_* .
\]
For every fixed cutoff apply the disk cutting theorem of Viklund
and Wang \cite[Theorem~3.6]{vw} to $Z_{\rho,R}/2$. The result is
the first four terms inside the braces in \eqref{compensated}
equal to $D_\C(Z_{\rho,R})+\IL(\eta)$. This proves
\eqref{compensated} without transporting a small circle through a
contact point. Only the combined limit is asserted.

Suppose all poles lie off the loop. For smooth regular part use the
exact inverse images of the holes in this last identity. In the
clipped regions the additional energies from the smooth remainder
and log derivatives tend to zero, since the maps are conformal at
the poles and $k(z)=az+b+O(1/z)$ at infinity. Replace each inverse
hole by a circle of radius $\rho_j/d_j$. The symmetric difference
has area $O(\rho_j^3)$ and energy density $O(\rho_j^{-2})$. At infinity
the analogous radial error is $O(1)$ at radius $R/|a|$, with density
$O(R^{-2})$. A source circle mean differs from the target mean by
$2\log d_j+o(1)$. Consequently the disk counterterms minus the
sphere counterterms tend to
$\sum_j(\chi_j^2/2-2\chi_j)\log d_j$. At infinity
$4(2\log|a|)-8\log|a|=0$. The traces are unchanged by clipping
away from the seam and the areas add by the Jacobian. This gives
\eqref{intrinsic} with the opposite sign for the counterterm
difference. To pass to a general $H^1$ regular part, use the anchored
Poincar\'e estimate in Lemma~\ref{gausspull} on each chart, inverting
the exterior for its Sobolev norm. The log derivatives have finite
Dirichlet integrals by \cite[Theorem~2.6]{vw}. Trace continuity and
the fixed-annulus cancellations then apply, without evaluating a
Sobolev function at an individual pole.
\end{proof}

Formula \eqref{compensated} uses only the two maps and fields at
finite cost. They determine the ambient field almost everywhere
and hence all its fixed-radius Sobolev traces after removal of the
explicit poles. At contact this formula keeps a single ambient
subtraction. Separate boundary insertion actions are not required.

\subsection{The Scope of the Result}
On the strict space one retains the lower bound and the upper bound
on compact sets by restriction. On $\cX$ the theorem includes limiting
contacts at no further charge beyond the two costs in \eqref{cost}.
A contact records the limit of a bulk mark. It does not replace the
bulk insertion by a boundary vertex. For example the spherical conformal
radius tends to zero at contact, whereas the unscaled derivative at
the preimage need not tend to zero. Even for circles it can stay
bounded away from zero. The theorem keeps the conformal radii globally.
On the open set where the marks are off the seam one can also read the
individual derivatives continuously. A full good LDP obtained by
deleting the contact configurations would contradict
Theorem~\ref{loop}.

The result concerns a probability on a sphere with fixed ambient
marks and a separate rooted loop. It gives neither independence of
the disks after cutting nor a law of quantum length on the seam.
An LDP retaining that length would require an estimate for a random
boundary chaos. The area Jacobian and the dual Sobolev estimate
by themselves supply no such estimate.

\phantomsection\label{refs}
\end{document}